\documentclass[11pt]{article}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\usepackage[T1]{fontenc}

\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,graphicx}
\usepackage[hmargin=1.00in,top=0.83in,bottom=0.86in]{geometry}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A fixed-radius entropy bound from local static reciprocity},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]

\numberwithin{equation}{section}
\newcommand{\av}{\mathbb E}
\newcommand{\ip}[2]{\langle #1,#2\rangle_\pi}
\newcommand{\Crob}{C_{\rm rob}}
\newcommand{\dd}{\,\mathrm d}
\title{A fixed-radius entropy bound\\ from local static reciprocity}
\author{Mark Gladden - Astra 6.2\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For finite binary single-spin-flip processes, can local static measurements bound stationary entropy production from above? Assume time-even spins, calibrated half-potential fields, and a common finite range for the forward rates and their stationary reversals. In units of a known flip clock, the symmetric rates must lie in an explicit neighborhood of independent flips; the stationary law need not be product. At each center we compare the two responses obtained by exchanging a field and a readout, using all parity pairs in a prescribed pair of nested balls. The entropy production per site is bounded by a local-parameter constant times the spatial mean of the squared maximum absolute defect in each rectangle. There is no additive error from the allowed symmetric-rate mismatch. At entropy density at least $s$, some fixed-radius pair has defect at least $c\sqrt{s}$, with $c$ independent of $s$ and lattice size. A two-spin circulation makes the exponent sharp. We give finite-field and sampling bounds under explicit preparation assumptions. A four-site example shows that forward range one need not imply reversed range one.
\end{abstract}

\section{What a static measurement can rule out}
Two spins can circulate around the four configurations of a square without changing their uniform one-time distribution. Applying a weak field to one spin and reading the stationary mean of the other breaks this ambiguity. If the two roles are exchanged, the slopes differ by order $|u|$ when the circulation is of strength $u$. The entropy produced per site, by contrast, is of order $u^2$. The calculation in Section~\ref{sec:examples} is exact. The question is whether weak defects of this sort can rule out a large total current when many interacting spins and an unknown stationary law replace the square.

A fixed pair of single-spin probes need not measure the current. We allow products of spins in a fixed ball, while the system outside the ball evolves freely. The interventions and the readouts are chosen geometrically. They do not use the stationary law or a preliminary reconstruction of microscopic rates. The guarantee does require independent information about the dynamics: it concerns local forward \emph{and reversed} rates whose symmetric part is close to independent flips. We neither identify that class from the data nor assume a single global approximation of the stationary law by a product measure.

The distinction from other dissipation measurements involves the direction of the bound and the information required. Harada and Sasa \cite{hs} relate a frequency-dependent fluctuation-response violation to dissipation for Langevin dynamics. Nishiyama and Hasegawa \cite{nh} bound Markov entropy production from above using dynamical activity and a maximal transition-rate ratio. Aslyamov and Esposito \cite{ae} express integrated covariances through excess observables, currents and activities. An integrated covariance is not in general the static cross-response to a specified kinetic perturbation. For the potential perturbation of Baiesi, Maes and Wynants~\cite{bmw}, Maes and Wynants~\cite[Prop.~2, Eq.~(23)]{mw} give the stationary response with the generator applied to the readout. Substitution in that identity gives our doubly filtered response formula~\eqref{double}. The identity does not specify which unfiltered local measurements control the entropy. Exchanging two fields already appears in the antisymmetric stiffness of a quasistatic probe~\cite[Sec.~V]{mn}. Here the fields and readouts are spin products in prescribed nested balls.

Other static experiments control different quantities. With separate barrier and force perturbations on a single transition, the ratio of two responses, when defined, determines the thermodynamic force on that edge, including at zero frequency; its entropy production rate also requires the edge current~\cite[Eqs.~(10)--(12)]{zl}. For kinetic perturbations, the response thermodynamic uncertainty relation bounds a current's squared response relative to its variance \emph{by} the entropy production rate~\cite{ape}. Small current responses in that inequality do not imply small dissipation. Our ceiling instead uses exchanged state fields and state readouts, without selecting individual transitions.

The proof first converts the irreversible part of each flip rate to a vector of local moments. It then compares those moments to responses of generator-filtered parities. Expanding the filtered parities in a known, larger ball removes the unknown filters from the measurement. Crucially, the remaining error is proportional to the irreversible rate itself. Section~\ref{sec:proof} gives the estimates. Sections~\ref{sec:examples} and~\ref{sec:stat} discuss examples, finite fields and observation time. Section~\ref{sec:limits} separates the bound from claims that would require different probes or weaker promises.

Three comparisons help delimit the examples and the mixing argument. In a chain with nearest-neighbor forward rates, Schm\"user and Schmittmann~\cite[Eq.~(20)]{ss} found a distance-two term at first order in the logarithm of the stationary weight. The stationary flip odds therefore need not have range one; Section~\ref{sec:limits} gives an exact four-site example for the reversed rate. In the XOR model of Lynn et al.~\cite[Sec.~VI, Fig.~4]{lynn}, pairwise marginal transitions are reversible although triplet dynamics are not. Our ring tests single-spin \emph{interventions} rather than marginal transitions. Finally, finite propagation for local Markovian generators~\cite[Thms.~1--2]{bk} and stability of local observables under rapid mixing, including for Glauber dynamics~\cite{cubitt}, precede our growing-radius argument. There the issue is how to turn a local flux into a static response witness, not propagation or stability by itself.

\section{A rectangular response table}
Let $\Lambda$ be a finite periodic lattice with undirected graph distance and $\Omega=\{-1,1\}^{\Lambda}$. All labels are even under physical time reversal. Write $x^i$ for $x$ with its $i$th spin flipped, $T_if(x)=f(x^i)$, and $\Delta_i=T_i-I$. The backward generator is $Lf=\sum_i c_i\Delta_i f$, where the strictly positive rates make the stationary law $\pi$ unique. The adjoint is taken in real $L^2(\pi)$. Define
\begin{equation}\label{rates}
 c_i^*(x)=\frac{\pi(x^i)c_i(x^i)}{\pi(x)},\qquad
 s_i=\frac{c_i+c_i^*}{2},\qquad a_i=\frac{c_i-c_i^*}{2}.
\end{equation}
Stationarity equates total incoming and outgoing flux at each configuration, so $L^*=\sum_i c_i^*\Delta_i$. Thus $S=(L+L^*)/2$ and $A=(L-L^*)/2$ have coefficients $s_i$ and $a_i$. The resolved stationary path-reversal entropy rate is
\begin{equation}\label{entropydef}
 \sigma=\sum_i e_i,\qquad e_i=\pi\!\left(c_i\log(c_i/c_i^*)\right).
\end{equation}
This is a rate per unit physical time. It does not resolve multiple reservoir channels hidden within a single observed flip.

Fix $R$ and write $U_i=B_R(i)$, $V_i=B_{2R}(i)$, $m=\max_i|U_i|$ and $v=\max_i|V_i|$. Assume that $c_i$ and $c_i^*$ are functions on $U_i$, not merely that all the $c_i$ are. In the clock units used below,
\begin{equation}\label{class}
 \|s_i-1\|_\infty\le\eta<1,\qquad |a_i(x)|\le b s_i(x),\qquad 0\le b<1.
\end{equation}
No spatial homogeneity is needed. For a state potential $g$ the perturbed rate and static response are
\[
 c_{i,h}^g(x)=c_i(x)e^{h\Delta_i g(x)/2},\qquad
 \chi(f,g)=\left.\frac{\dd}{\dd h}\pi_h^g(f)\right|_{h=0},\qquad
 K(f,g)=\chi(f,g)-\chi(g,f),
\]
where $\pi_h^g$ is the stationary law of the perturbed dynamics. For a subset $C$, write $w_C(x)=\prod_{j\in C}x_j$. We measure
\[
 \epsilon_i=\max_{C\subseteq V_i,\,D\subseteq U_i}|K(w_C,w_D)|.
\]
Computing each $K$ requires both field/readout orientations (Figure~\ref{fig:geometry}). There are at most $2^{v+m}$ pairs at a site; the bound is independent of system size at fixed geometry, not polynomial in the neighborhood volume.

\begin{figure}[tb]
\centering\includegraphics[width=.93\linewidth]{figures/geometry.pdf}
\caption{One measurement center on a ten-site ring ($R=2$). The five dark vertices form $U_i$; adding the four light vertices gives $V_i$. The unfilled vertex lies outside both balls. Each of the $512$ outer parities labels a row and each of the $32$ inner parities a column. The rectangle is schematic, not to scale.}
\label{fig:geometry}
\end{figure}

Define the following constants:
\begin{align}
 r&=(1+\eta)/(1-\eta),& \ell&=(1-\eta)^m,& u&=(1+\eta)^m,\notag\\
 \beta&=\tfrac14\eta m\sqrt u\,(3+\sqrt r),&
 g_*&=\sqrt\ell-\beta.&&\label{small}
\end{align}
Let $C_b=b^{-1}\log((1+b)/(1-b))$ for $b>0$, with $C_0=2$, and set
\begin{align}
 H&=\min\{2^{m/2}(1+\eta)(1+b),\,1+2^{m/2}[\eta+b(1+\eta)]\},\notag\\
 W_m^2&=\sum_{d=1}^m\binom md\!\left(\frac d{d+1}\right)^2,\qquad
 \Crob=\frac{C_b H^4 W_m^2}{(1-\eta)g_*^2}.\label{constants}
\end{align}
\begin{theorem}[Static entropy ceiling]\label{thm}
Under the locality, clock and perturbation hypotheses above, if $g_*>0$ then
\begin{equation}\label{mainbound}
 \frac{\sigma}{|\Lambda|}\ \le\ \Crob\,\frac{1}{|\Lambda|}\sum_i\epsilon_i^2.
\end{equation}
In particular, entropy density at least $s>0$ forces a defect of magnitude at least $\sqrt{s/\Crob}$ for some prescribed pair in some ball. For fixed local parameters the probe radius $2R$ need not grow as $s$ decreases.
\end{theorem}
The condition $\eta\le 1/(4m)$ is sufficient: $\sqrt\ell\ge\sqrt{3}/2$ by Bernoulli's inequality and $\beta\le e^{1/8}(3+\sqrt{5/3})/16<0.304$. We claim no necessity for this threshold. Across volumes we use a common $R$, a uniform upper bound on the neighborhood sizes, and fixed $\eta,b$ for which the resulting $g_*$ stays positive and bounded away from zero. Theorem~\ref{thm} bounds the spatial mean; it does not bound each $e_i$ by its own $\epsilon_i^2$. When $\eta=0$, detailed balance for $S$ forces $\pi$ to be uniform, so the independent symmetric-flip case is included.

\section{Proof of Theorem~\ref{thm}}\label{sec:proof}
We first record the response identity to fix the signs and factors of two. All inverses below act on mean-zero functions, and constants can be removed from either argument of $K$. The field derivative of the generator sends $f$ to $[L(gf)-gLf-fLg]/2$. Its stationary mean is $-\ip{f}{Sg}$. Differentiating stationarity gives $L^*q=Sg$ for the derivative $q$ of the stationary density relative to $\pi$. Thus $\chi(f,g)=\ip{f}{Bg}$ with $B=(L^*)^{-1}S$. In particular $\chi(Lf,g)=\ip{f}{Sg}=\chi(Lg,f)$ whether or not the dynamics is reversible \cite[Prop.~2]{mw}. With a generator on \emph{both} arguments, subtraction instead gives
\begin{equation}\label{double}
 K(Lf,Lg)=\ip{Sf}{Ag}-\ip{Af}{Sg}.
\end{equation}
Indeed $\chi(Lf,Lg)=\ip{Sf}{Lg}$ and the two $S$--$S$ terms cancel. On the full centered space $L^*(B-B^*)L=SA+AS$. If all pairs have zero defect, the anticommutator vanishes. In an eigenbasis of the negative definite $S$ its $(k,j)$ entry is $(s_k'+s_j')A_{kj}$ with $s_k',s_j'<0$, hence $A=0$. This complete-space converse alone gives no fixed-radius upper bound.

\subsection{One-ball marginal comparison}
Reversibility of $S$ means $\pi(x)s_j(x)=\pi(x^j)s_j(x^j)$. The ratio of the two conditional probabilities for spin $j$ lies between $1/r$ and $r$. Hence either conditional probability, with all other spins fixed, lies between $(1-\eta)/2$ and $(1+\eta)/2$. Averaging over some conditioning coordinates leaves these bounds unchanged. For $|U|\le m$ the probability chain rule now bounds the density $p_U$ of $\pi_U$ relative to uniform measure $\mu_U$:
\[
 \ell\le p_U\le u .
\]
Changing variables $x\mapsto x^j$ also gives $\|T_j\|_{2,\pi}\le\sqrt r$ as an operator. No density comparison on the entire lattice enters the proof.

\subsection{A frame for the irreversible rate}
Let $t_i=\|a_i\|_{2,\pi}$ and $h_i=a_i x_i$, a function on $U_i$. Since $Ax_i=-2h_i$, $A^*=-A$, and $A1=0$, one has $\pi(h_i)=0$. Define $M_{i,C}=\ip{w_C}{h_i}$ for nonempty $C\subseteq U_i$. The functions $w_C$ are orthonormal under $\mu_{U_i}$, not in general under $\pi$. Apply uniform Parseval to $p_{U_i}h_i$. Its constant coefficient vanishes, so with $U=U_i$,
\begin{equation}\label{frame}
 \sum_{\varnothing\ne C\subseteq U_i}M_{i,C}^2
 =\int (p_U h_i)^2\dd\mu_U
 \ge \ell\int h_i^2\dd\pi_U=\ell\,t_i^2 .
\end{equation}

\subsection{Separate independent flips from the actual symmetric dynamics}
Write $S_0=\sum_j\Delta_j$ and $E=S-S_0$. Take $g=x_i$, $f=w_C$, $d=|C|\ge1$. Algebraically $S_0f=-2df$ and $S_0g=-2g$. Using these relations in \eqref{double}, together with $\ip{Af}{g}=-\ip{f}{Ag}$, yields
\begin{align}
 K(Lw_C,Lx_i)&=4(d+1)M_{i,C}+\mathcal E_{i,C},\label{split}\\
 \mathcal E_{i,C}&=\ip{Ew_C}{Ax_i}-\ip{Aw_C}{Ex_i}.\notag
\end{align}
In particular, no integration by parts is made with $S_0$. Its adjoint in $L^2(\pi)$ is not assumed to be itself.

\subsection{Eliminate the unknown filters}
For any function supported on $m$ spins, its uniform Walsh coefficients satisfy $\|\widehat f\|_1\le 2^{m/2}\|f\|_\infty$ by Cauchy--Schwarz and Parseval. Apply this either to $c_j$ directly or to $c_j-1=(s_j-1)+a_j$ before adding back the constant. Equation~\eqref{class} gives $\|\widehat c_j\|_1\le H$. Since
\[
 Lw_C=-2w_C\sum_{j\in C}c_j,
\]
its support is in $V_i$ and its coefficient sum is at most $2dH$; multiplication by $w_C$ just permutes Walsh indices. Similarly $Lx_i$ has support in $U_i$ and coefficient sum at most $2H$. Bilinearity against the rectangular table bounds $|K(Lw_C,Lx_i)|/[4(d+1)]$ by $H^2d\,\epsilon_i/(d+1)$. Denote the vector of these normalized responses by $\mathbf y$. Summing first over the subsets at fixed $i$ gives
\begin{equation}\label{raw}
 \|\mathbf y\|_{\ell^2(i,C)}\le H^2 W_m\|\epsilon\|_{\ell^2(i)}.
\end{equation}
The implementation measures ordinary parity slopes only, not the rate-dependent coefficients used in this inequality.

\subsection{Absorb a vector error}
For a function $f$ on $U_i$, $\|Ef\|_{2,\pi}\le m\eta(1+\sqrt r)\|f\|_{2,\pi}$ by the flip bound. For $f=\sum_{C\ne\varnothing}z_C w_C$ the marginal estimate gives $\|f\|_{2,\pi}\le\sqrt u\,\|z\|_2$. The vector $(\ip{Ew_C}{Ax_i})_C$ thus has Euclidean norm at most $2 t_i m\eta(1+\sqrt r)\sqrt u$ by duality. After componentwise division by $4(d+1)\ge8$ the bound is
\[
 \frac{m\eta(1+\sqrt r)\sqrt u}{4}\,t_i.
\]
For the second term of \eqref{split}, move the actual skew-adjoint $A$ to the second slot. The function $Ex_i=-2(s_i-1)x_i$ is supported on $U_i$ and bounded in absolute value by $2\eta$. Hence $\|AEx_i\|_{2,\pi}\le4\eta\sum_{j\in U_i}t_j$, by the pointwise bound on each nonzero difference. The same synthesis inequality and division by at least eight give a second vector norm at most
\[
 \frac{\eta\sqrt u}{2}\sum_{j\in U_i}t_j .
\]
For the neighborhood sum, Cauchy--Schwarz in each row gives $\sum_i(\sum_{j\in U_i}t_j)^2\le m\sum_j t_j^2\,|\{i:j\in U_i\}|\le m^2\|t\|_2^2$. The second factor of $m$ is the column bound: $j\in U_i$ iff $i\in U_j$ in the undirected metric. This is where the error couples different centers. Consequently the full error in the normalized \eqref{split} has norm at most $\beta\|t\|_2$. Equations~\eqref{frame} and \eqref{raw} imply
\begin{equation}\label{absorb}
 (\sqrt\ell-\beta)\|t\|_2\le H^2 W_m\|\epsilon\|_2 .
\end{equation}
Bounding the error instead by a fixed multiple of $\eta$ would leave a spurious detection threshold even as the irreversible part tends to zero.

\subsection{Pass from rates to entropy}
The weights $\pi(x)s_i(x)$ and $\pi(x)a_i(x)$ are respectively even and odd on each pair $\{x,x^i\}$. In particular $z_i=a_i/s_i$ changes sign under the flip. The symmetric term in the entropy cancels. Monotonicity of $\operatorname{atanh}(z)/z$ on $[0,1)$ (with its continuous value at zero) gives
\[
 0\le e_i
 =\pi\!\left(a_i\log\frac{1+z_i}{1-z_i}\right)
 \le C_b\,\pi(a_i^2/s_i)\le \frac{C_b}{1-\eta}\,t_i^2 .
\]
Combine this estimate with the square of \eqref{absorb} and divide by $|\Lambda|$. This proves Theorem~\ref{thm}.

\section{Sharpness and interacting examples}\label{sec:examples}
\paragraph{A four-configuration circulation.}
Give two spins symmetric rates $s_1=s_2=1$ and skew rates $a_1=u x_1x_2$, $a_2=-u x_1x_2$, with $|u|<1$. The weights are uniform: the skew rates reverse sign on their own edges and sum to zero at each vertex. Formula~\eqref{entropydef} yields
\[
 s(u)=\sigma/2=u\log\frac{1+u}{1-u}=2u^2+O(u^4).
\]
The generator sends $x_1$ to $-2x_1-2u x_2$ and $x_2$ to $2u x_1-2x_2$. On this two-dimensional space $S=-2I$, so $B=(L^*)^{-1}S$ gives $|K(x_1,x_2)|=2|u|/(1+u^2)$. On the remaining nonconstant parity $x_1x_2$, $L=L^*=S$ and the skew response is zero. Thus the \emph{largest} entry is $O(|u|)$, not just one selected entry. Already on this lattice no uniform lower guarantee of order $s^\alpha$ with $\alpha<1/2$ can hold, even with $\eta=0$ and a fixed promised $b\in(0,1)$.

\paragraph{A nonproduct invariant measure.}
For illustration take a ring with Gibbs law proportional to $\exp(J\sum_i x_i x_{i+1})$ and the directed Ising rates studied by Godr\`eche \cite{god}:
\[
 s_i=1-\tfrac12\tanh(2J)x_i(x_{i-1}+x_{i+1}),\qquad
 a_i=d\,x_i(x_{i+1}-x_{i-1}).
\]
When the neighbors agree, the forward and reverse rates coincide in the stationary sense of \eqref{rates}, since their ratio across the edge is the Gibbs weight ratio. When they differ, the Gibbs weights agree across the flip, $s_i=1$, and $a_i$ changes sign. Summing the $a_i$ around the ring gives zero. Hence the proposed law is invariant and the actual reversed rates are $s_i-a_i$. Here $R=1$, $\eta=\tanh(2|J|)$ and $b=2|d|<1$. Taking $J\ne0$ small enough for $g_*>0$ gives an admissible nonproduct example with $d\ne0$.

A second check uses the ring energy $H_0=-\sum_i(J_i x_i x_{i+1}+h_i x_i)$, $\pi\propto e^{-H_0}$ and $s_i=\exp(-\Delta_iH_0/2)$. For an adjacent pair $(i,j)$ let $H_{\rm touch}$ sum all energy terms meeting either endpoint. Add $q_{ij}x_ix_j e^{H_{\rm touch}}$ to $a_i$ and its negative to $a_j$. After multiplication by $\pi$ the remaining Boltzmann factor is independent of the two endpoints, so the current is odd on the relevant flips and divergence-free. This is an instance of the local configuration-cycle construction of De Carlo and Gabrielli \cite{dcg}, not a new construction of stationary measures. The rates and their reversals have range two. Small couplings \emph{and fields} control $\eta$; rescaling the currents enforces the given $b$.

In a ten-site ring of this kind the outer ball contains nine sites, strictly fewer than the ring. Enumerating the $512\times32$ rectangular table at each center gives a largest local defect of $0.34548268$ at entropy density $0.06203736$, compared with the guaranteed minimum $0.00231869$. Figure~\ref{fig:sweep} contrasts this strictly local check with a separate eight-site weak-drive sweep at fixed, nonzero symmetric-rate mismatch. The ten-site check exhibits a detectable local pair; it does not show a tighter entropy ceiling than the rate promises alone. The numerical inputs for both panels and Figure~\ref{fig:time} are specified at the end of the article.
\begin{center}\begin{minipage}{\linewidth}\captionsetup{hypcap=false}
\centering\includegraphics[width=.98\linewidth]{figures/sweep.pdf}
\captionof{figure}{Two different tests. \textbf{A:} On a nonproduct eight-site ring, drive ratios $\max_{i,x}|a_i(x)/s_i(x)|=10^{-4},10^{-3},10^{-2},10^{-1}$ give the four points from left to right ($\eta=0.04923$, promised $b=0.35$). Circles are maxima taken over the full $256\times256$ parity table, not the rectangle. Open squares are lower guarantees for the smaller rectangle; no fit is shown. \textbf{B:} On a ten-site ring, the filled circle is the maximum actually enumerated over local $512\times32$ rectangles; the open square is its guaranteed lower bound.}
\label{fig:sweep}
\end{minipage}\end{center}

\section{Finite fields and time averages}\label{sec:stat}
These estimates concern implementing the table when the clock, kinetic field convention and structural bounds are known. They do not certify those assumptions. First note that the model class supplies a useful mixing rate,
\[
 \lambda=2(1-m\eta)>0 .
\]
Indeed $g_*>0$ implies $m\eta<1$ since $\beta\ge m\eta$ and $\sqrt\ell\le1$. To see the quantitative relaxation, couple two copies of the reversible $S$ dynamics using Hamming distance. A disagreeing spin has separate flips in the two copies and coalesces at total rate at least $2(1-\eta)$. At an agreeing site use common flips at the smaller of its two rates. An excess flip requires a discrepancy among its other neighbors and has rate at most $2\eta$ times their number. Each discrepancy can affect at most $m-1$ agreeing sites. Thus the expected distance contracts at rate $\lambda$. This bounds the Lipschitz seminorm of the $S$ semigroup by $e^{-\lambda t}$ times its initial value. Applying it to a nonconstant eigenfunction of the self-adjoint $S$ gives its $L^2(\pi)$ gap at least $\lambda$. For $P_t=e^{tL}$ on centered functions,
\[
 \partial_t\|P_t f\|_{2,\pi}^2=2\ip{P_tf}{S P_t f}
 \le-2\lambda\|P_t f\|_{2,\pi}^2 .
\]
In particular $\|L^{-1}\|_{2,\pi}\le1/\lambda$. The reasoning uses dissipation by $S$, not a nonnormal eigenvalue-gap hypothesis for $L$.

\paragraph{Finite-field bias.}
Let $k$ bound the support size of each field in the tested pairs. For the complete table take $k=v$; a specified pair may use a smaller $k$. Put $c_+=(1+\eta)(1+b)$ and $D_k=c_+k(1+\sqrt r)$. For a parity on at most $k$ sites, a complex field $z$ satisfies $\|L_z-L\|\le D_k(e^{|z|}-1)$: only its support contributes, and $|\Delta_i w_C|/2\le1$. In complexifying the density equation use the $\pi$-weighted algebraic transpose, denoted $L_z^\top$ here, not a conjugate transpose in $z$. It is holomorphic, has the same norm estimate for its perturbation, and leaves zero-mass densities invariant. At $z=0$ it is $L^*$. For
\[
 \rho=\rho_k=\log(1+\lambda/(2D_k))
\]
the inverse of $L_z^\top$ on zero mass has norm at most $2/\lambda$ for $|z|\le\rho$ by the Neumann series. Solving $L_z^\top(q_z-1)=-(L_z^\top-L^*)1$ gives an analytic unit-mass stationary density with $\|q_z-1\|_2\le1$; for real fields it is the actual density. Each readout with $|f|\le1$ therefore has analytic stationary mean bounded in modulus by two.

Let $K_h$ replace each of the two derivatives in $K$ by a symmetric difference at $\pm h$. Cauchy's coefficient estimate and the odd-power geometric series give, for $0<h\le\rho/2$,
\[
 |K_h-K|\le\frac{4h^2}{\rho^3(1-h^2/\rho^2)}
             \le\frac{6h^2}{\rho^3}.
\]
For a target signal $\delta$, choose $h=\min\{\rho/2,\sqrt{\delta\rho^3/48}\}$ and mean tolerance $a=h\delta/16$. The bias is at most $\delta/8$. Four means, each accurate to $a$, add error at most $2a/h=\delta/8$. For $Q$ tested pairs and failure probability $\zeta$, independent stationary snapshots \emph{under each field} give all four means of every pair to the needed accuracy if the number per mean satisfies
\[
 n\ge \frac{512}{h^2\delta^2}\log(8Q/\zeta).
\]
This is Hoeffding's inequality for observations in $[-1,1]$ followed by a union bound. On this event threshold $\delta/2$ distinguishes an exactly reciprocal table from a tested entry of size at least $\delta$. If instead a complete measured table has uniform entrywise error $\tau$, \eqref{mainbound} holds with each $\epsilon_i$ replaced by $\widehat\epsilon_i+\tau$. Measurement error has a floor; the structural mismatch within the promise adds no separate one.

\paragraph{Finding a center.}
On centered observables, $B=I/2+(L^*)^{-1}L/2$. The covariance part cancels in $K$. A parity has centered norm at most one and its generator is bounded by $2c_+$ times its support size. Hence $\epsilon_i\le M_K=c_+(m+v)/\lambda$. By \eqref{mainbound}, at entropy density at least $s$ the mean of $\epsilon_i^2$ is at least $s/\Crob$. Splitting this mean above and below $\delta=\sqrt{s/(2\Crob)}$ shows that at least $s/(2\Crob M_K^2)$ of centers reach $\delta$. Thus
\[
 J=\left\lceil(2\Crob M_K^2/s)\log(2/\zeta)\right\rceil
\]
independent uniform centers with replacement miss them all with probability at most $\zeta/2$. One may test $Q\le J2^{m+v}$ pairs with the remaining error budget. The per-mean snapshot count scales as $s^{-3/2}$ up to logarithms for small $s$, and the total count as $s^{-5/2}$ up to logarithms, at fixed local parameters. If a witnessing ball in the ten-site example is supplied in advance, the uniform table uses $k=v=9$, $Q=16{,}384$ and the full guaranteed signal $0.00231869$. The sufficient count at $95\%$ confidence is roughly $1.25\times10^{18}$ snapshots per mean, not a lower bound on the cost. These bounds do not make enumeration cheap.

\paragraph{A correlated continuous-time alternative.}
Suppose each real-field trajectory starts in the \emph{unperturbed stationary law} $\pi$. It need not start stationary for that field. Since $\|L_h^\top-L^*\|\le\lambda/2$, the real zero-mass density semigroup contracts in baseline $L^2(\pi)$ at rate $\kappa=\lambda/2$ by the energy inequality. With $q_t=e^{tL_h^\top}1$ and stationary density $q_h$, we have $\|q_t-q_h\|_2\le e^{-\kappa t}$ and $\|q_t\|_2\le3$. Put $F=f-\pi_h(f)$, $m_u=\pi(q_u F)$ and $v_u=q_u F-m_u q_h$. Then $|m_u|=|\pi((q_u-q_h)f)|\le e^{-\kappa u}$ and $v_u$ has zero mass and norm at most eight. For $t\ge u$, the Markov property and $\pi(q_h F)=0$ imply
\[
 |\av[F(X_u)F(X_t)]|
 =|\ip{e^{(t-u)L_h^\top}v_u}{f}|\le 8e^{-\kappa(t-u)}.
\]
Integration over the time square yields
\[
 \av\left[\left(\frac1T\int_0^T f(X_t)\dd t-\pi_h(f)\right)^2\right]
 \le \frac{32}{\lambda T}.
\]
Chebyshev and the same union bound suffice for $T\ge128Q/(\lambda\zeta a^2)$ per mean. No independence along a trajectory is required. With random-center search, accumulating all $4Q$ trajectories gives a conservative total time of order $s^{-7/2}$ up to logarithms. Neither baseline preparation time nor the effect of replacing continuous observation by coarse discrete samples is bounded here. Figure~\ref{fig:time} compares the bound with finite-matrix moments: at $T=200$ the mean-square error is $0.004967$, versus the upper bound $0.107106$.
\begin{center}\begin{minipage}{\linewidth}\captionsetup{hypcap=false}
\centering\includegraphics[width=.83\linewidth]{figures/trajectory.pdf}
\captionof{figure}{Time averaging in a seven-site nonproduct example. The trajectory starts in the unperturbed stationary law and evolves under the field $g=x_1x_2$ at $h=\rho_2/2=0.0603654\ldots$, using the support of this pair, not the full seven-site table. Filled circles give the mean-square error about the field-stationary mean of the readout $f=x_0$ (zero-based sites), computed from a block matrix exponential. Open squares are $32/(\lambda T)$. The points are evaluations at five observation times, not estimates from simulated paths.}
\label{fig:time}
\end{minipage}\end{center}

\section{Limits of the assumptions and probes}\label{sec:limits}
\paragraph{Forward locality does not imply reverse locality.}
On a four-site ring indexed $0,1,2,3$, set $c_0=1+p x_0x_1$, $c_1=1+p x_1x_2$, $c_2=c_3=1$ with $0<p\le1/5$. These forward rates approach independent flips uniformly. The stationary density relative to uniform is
\[
 1+\alpha x_0x_1+\beta' x_1x_2+\gamma x_0x_2,\qquad
 \alpha=-p/2-p^3/8,\quad \beta'=-p/2,\quad \gamma=p^2/4 .
\]
The three moment equations are $4\alpha=-2p(1+\gamma)$, $4\beta'=-2p$ and $4\gamma=-2p\beta'$. The remaining nonconstant sectors vanish by global sign symmetry on the first three spins and independence of the fourth. Normalization is immediate and $|\alpha|+|\beta'|+|\gamma|<1$. Holding $x_0=x_1=x_3=1$, the difference of the reversed rates at $x_2=1$ and $x_2=-1$, by \eqref{rates}, is
\[
 \frac{(1-p)p^4}{4[(1+\alpha)^2-(\beta'+\gamma)^2]}>0 .
\]
Changing a spin at distance two changes $c_0^*$ even for arbitrarily small forward perturbations. At $p=1/5$ the difference is exactly $320/800101$. Forward range one therefore does not supply reversed range one. The example does not rule out an entropy bound under other locality assumptions.

\paragraph{Static data do not specify a clock or a kinetic convention.}
Multiplying all rates by $\nu>0$ preserves all stationary tilted laws and their derivatives but multiplies $\sigma$ by $\nu$. If the reference flip rate is $\nu$, the right hand side of \eqref{mainbound} in physical units must be multiplied by $\nu$. As a distinct failure, for the exit-only tilt \cite[Sec.~6]{mw} $\widetilde c_{i,h}^g(x)=c_i(x)e^{-h g(x)}$ the stationary law is proportional to $\pi(x)e^{h g(x)}$ even for irreversible dynamics: the tilted edge fluxes are a common multiple of the original ones. Now $\chi$ is a covariance and $K$ vanishes for all pairs. Knowing only a ratio change across an edge does not fix the intervention.

\paragraph{One-site probes need not suffice.}
On a ring with $n\ge5$ sites take $a_i=p x_i(x_{i+1}x_{i+2}-x_{i-2}x_{i-1})$, $s_i=1$, $0<|p|<1/2$. Each $a_i$ is odd across its flip and the sum telescopes. Thus $\pi$ is uniform. For global spin inversion $\mathcal C$, $L^*=\mathcal C L\mathcal C$, because inversion changes all $a_i$ signs. Each singleton $x_i$ is odd under $\mathcal C$ and has $Sx_i=-2x_i$. Conjugating the centered inverse by $\mathcal C$ therefore gives $\chi(x_i,x_j)=\chi(x_j,x_i)$ for all pairs. Yet \eqref{entropydef} gives entropy per site $p\log((1+2p)/(1-2p))>0$, since $a_i$ equals $0$ with probability $1/2$ and $\pm2p$ with probability $1/4$ each. The inversion in this argument is an algebraic symmetry, not a change in physical time reversal.

\paragraph{The broader locality result uses mixing.}
For comparison, retain the time-even states and half-potential tilt but do not require locality of the reversal or near-independent symmetric rates. We give a separate growing-radius estimate under a mixing assumption. Consider a fixed-dimensional finite periodic box, fixed finite alphabet $q$, all single-site changes allowed with normalized forward rates in $[a,1]$, $0<a<1$, uniform range $R\ge1$, and a \emph{volume-uniform} centered semigroup bound $\|P_t\|_{2\to2}\le M e^{-\lambda t}$. Here a transition $x\to y$ is tilted by $\exp(h[g(y)-g(x)]/2)$, and the probes may range over all bounded local state functions. The following argument uses neither a fixed set of parity pairs nor a fixed probe radius.

At stationarity the $\log\pi$ terms cancel in the total entropy, leaving the entropy sum of local fluxes times forward log-rate ratios. Group by the two patterns differing at the central spin within a fixed $R$-ball. Each difference of marginal directed fluxes is $J(f,g)=\ip{f}{Lg}-\ip{Lf}{g}$ for their pair of indicators. The number of edges per center and the log-rate ratios are bounded by local constants. Thus entropy density at least $s$ yields $|J(f,g)|\ge c s$ at some center. Put $D=L-L^*$. Equation~\eqref{double} implies $L^*D+DL=2L^*(B-B^*)L$. Integration of the derivative of $P_t^* D P_t$ gives
\[
 J(f,g)=J(P_Tf,P_Tg)-2\int_0^T K(P_t Lf,P_t Lg)\dd t .
\]
For these local indicators $\|Lf\|_\infty,\|L^2 f\|_\infty$ and the corresponding norms for $g$ are bounded by fixed constants by locality. The endpoint term is $O(M^2e^{-2\lambda T})$, since $|\langle P_T f,L P_T g\rangle_\pi|=|\langle P_T(f-\pi f),P_T Lg\rangle_\pi|$ and similarly with $f,g$ exchanged. At $T=O(\log(1/s))$ chosen to make this at most $cs/2$, some $t\le T$ gives defect at least $cs/(4T)$. The two filtered signals are uniformly bounded.

For completeness, truncate these functions by setting the exterior of a ball of radius $r'$ to a fixed reference configuration in their arguments (not in the process). A rate-one target clock for each new label plus thinning realizes the dynamics. Reading $P_t Lf$ backward from its initial support in $B_{2R}$, each dependency chain of $k$ clock rings has at most $(q m)^k$ choices per starting site, time-ordered intensity at most $T^k/k!$, and displacement at most $kR$. Summing with weight $e^k$ bounds the sum of single-coordinate oscillations outside $B_{r'}$ by $E=C\exp(qmeT-(r'-2R)/R)$. This bounds the uniform truncation error by telescoping. The generator of the truncation error is bounded by $(q-1)(2|B_{r'}|+1)E$: at interior sites use twice the uniform error, at exterior sites sum the original oscillations. The same holds for $g$. Since $\|L^{-1}\|\le M/\lambda$, the representation $B=I/2+(L^*)^{-1}L/2$ bounds the error in $K$ by a constant times the sum of these errors when they are at most one. In fixed dimension the ball volume grows polynomially, so $r'=O(\log(1/s))$ can make the response error less than $cs/(8T)$. For small $s$ at fixed parameters, dividing the truncated functions by their common uniform bound gives a defect $\Omega(s/\log(1/s))$ for bounded probes in one such ball. No rate-independent fixed-radius parity guarantee follows from this argument, and a bound on eigenvalues of a nonnormal generator does not supply its uniform semigroup estimate.

\section*{Reproducing the finite examples}
Number sites from zero in cyclic order. For the cycle-current model of Section~\ref{sec:examples}, initialize NumPy's PCG64 generator with the seed below. Draw, in order, $n$ uniform variates on $[0.5,1)$ for $J_i/0.025$, $n$ on $[-1,1)$ for $h_i/0.00625$, then $n$ standard normals for the edge coefficients $q_{i,i+1}$. Form all the raw currents and multiply them by one common factor to obtain the listed drive $d=\max_{i,x}|a_i/s_i|$. For each guarantee use $R=2$, $m=5$, $b=0.35$ and the unrounded $\eta=\max_{i,x}|s_i-1|$.
\begin{center}\small
\begin{tabular}{lrrll}
\hline
Test & $n$ & Seed & Actual drive $d$ & $\eta$ (rounded)\\
\hline
Figure~\ref{fig:sweep}A & 8 & 1220 & $10^{-4},10^{-3},10^{-2},10^{-1}$ & 0.049230\\
Figure~\ref{fig:sweep}B & 10 & 1202 & 0.35 & 0.048750\\
Figure~\ref{fig:time} & 7 & 1210 & 0.35 & 0.050615\\
\hline
\end{tabular}
\end{center}
The ten-site snapshot count uses the known ball ($Q=16{,}384$, $k=9$), $\zeta=0.05$ and $h=3.3510\times10^{-5}$; it is a sufficient count per mean. The seven-site trajectory instead uses $k=2$, field $g=x_1x_2$, readout $f=x_0$ and the baseline law at time zero. Run \texttt{python3 supplement/examples.py} in the accompanying source to regenerate the points, guarantees and snapshot count. The script uses double precision; the large count is reported only to illustrative accuracy.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\clearpage
\begin{thebibliography}{99}
\bibitem{bmw} M. Baiesi, C. Maes and B. Wynants, Nonequilibrium linear response for Markov dynamics, I: jump processes and overdamped diffusions, \emph{J. Stat. Phys.} 137 (2009), 1094. \href{https://arxiv.org/abs/0909.5306}{arXiv:0909.5306}.
\bibitem{mw} C. Maes and B. Wynants, On a response formula and its interpretation, \emph{Markov Processes Relat. Fields} 16 (2010), 45--58. \href{https://arxiv.org/abs/0910.2320}{arXiv:0910.2320}.
\bibitem{nh} T. Nishiyama and Y. Hasegawa, Upper bound for entropy production in Markov processes, \href{https://doi.org/10.1103/PhysRevE.108.044139}{\emph{Phys. Rev. E} 108 (2023), 044139}. \href{https://arxiv.org/abs/2306.15251}{arXiv:2306.15251}.
\bibitem{hs} T. Harada and S.-i. Sasa, Equality connecting energy dissipation with violation of fluctuation-response relation, \emph{Phys. Rev. Lett.} 95 (2005), 130602. \href{https://arxiv.org/abs/cond-mat/0502505}{arXiv:cond-mat/0502505}.
\bibitem{ae} T. Aslyamov and M. Esposito, Integrated covariances as excess observables weighted by currents and activities, \href{https://doi.org/10.1103/qkyn-rmcg}{\emph{Phys. Rev. E} 113 (2026), 054137}. \href{https://arxiv.org/abs/2507.07876}{arXiv:2507.07876}.
\bibitem{god} C. Godr\`eche, Rates for irreversible Gibbsian Ising models, \emph{J. Stat. Mech.} (2013), P05011. \href{https://arxiv.org/abs/1302.5279}{arXiv:1302.5279}.
\bibitem{dcg} L. De Carlo and D. Gabrielli, Gibbsian stationary non equilibrium states, \emph{J. Stat. Phys.} 168 (2017), 1191--1222. \href{https://arxiv.org/abs/1703.02418}{arXiv:1703.02418}.
\bibitem{mn} C. Maes and K. Neto\v{c}n\'y, Nonequilibrium corrections to gradient flow, \emph{Chaos} 29 (2019), 073109. \href{https://arxiv.org/abs/1904.00379}{arXiv:1904.00379}.
\bibitem{zl} J. Zheng and Z. Lu, Spectral duality and thermodynamic bounds on finite-frequency fluctuation responses, \href{https://arxiv.org/abs/2602.18631v3}{arXiv:2602.18631v3} (2026).
\bibitem{ape} T. Aslyamov, K. Ptaszy\'nski and M. Esposito, Nonequilibrium fluctuation-response relations: from identities to bounds, \emph{Phys. Rev. Lett.} 134 (2025), 157101. \href{https://arxiv.org/abs/2410.17140}{arXiv:2410.17140}.
\bibitem{ss} F. Schm\"user and B. Schmittmann, Non-equilibrium stationary state of a two-temperature spin chain, \emph{J. Phys. A} 35 (2002), 2567--2580. \href{https://arxiv.org/abs/cond-mat/0206345}{arXiv:cond-mat/0206345}.
\bibitem{lynn} C. W. Lynn, C. M. Holmes, W. Bialek and D. J. Schwab, Emergence of local irreversibility in complex interacting systems, \href{https://arxiv.org/abs/2203.01916}{arXiv:2203.01916} (2022).
\bibitem{bk} T. Barthel and M. Kliesch, Quasi-locality and efficient simulation of Markovian quantum dynamics, \emph{Phys. Rev. Lett.} 108 (2012), 230504. \href{https://arxiv.org/abs/1111.4210}{arXiv:1111.4210}.
\bibitem{cubitt} T. S. Cubitt, A. Lucia, S. Michalakis and D. P\'erez-Garc\'ia, Stability of local quantum dissipative systems, \href{https://arxiv.org/abs/1303.4744}{arXiv:1303.4744}.
\end{thebibliography}
\end{document}